\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcounter{algorithm}
\newenvironment{algorithm}{\begin{figure}[!ht]\refstepcounter{algorithm}}{\end{figure}}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\codeurl}{https://github.com/Nth-Research-Collective/research/tree/main/projects/cra-boundedness-undecidable}
\title{Upper Boundedness of Copyless Linear Min-Plus Cost Register Automata Is $\Sigma^0_2$-Complete with Six Registers}
\author{Ian D'Ambrosio\\Nth Research Collective}
\date{December 21, 2026 (version 2)}
\begin{document}
\maketitle

\begin{abstract}
Almagor, Cadilhac, Mazowiecki, and P\'erez (2018) asked whether existential upper boundedness is decidable for copyless linear integer min-plus cost register automata.
We prove $\Sigma^0_2$-completeness for deterministic automata with six registers, binary input, zero initialization and resets, and shifts in $\{-1,0,1\}$.
For the nonnegative rational model, we obtain $\Sigma^0_2$-completeness of zero isolation and its equivalent numerator-one comparison.
This result uses six registers, unit initialization and resets, and factors in $\{1/2,1,2\}$.
The reduction checks repeated two-counter trials with one-sided inequalities.
A spurious trial that passes the inequalities has positive net imbalance and cannot increase the score.
Lean 4 verifies both completeness statements against separate frozen specifications.
\end{abstract}

\section{Results and model}\label{sec:model}
An input table has finitely many states, numbered from $0$, with initial state $0$.
Each state has one transition per bit and one output expression.
A transition specifies a target state and six simultaneous register updates.
An update is a reset or a nonempty list of pairs $(i,c)$, where $i$ names an old register and $c\in\{-1,0,1\}$.
Copylessness means that each old register occurs at most once across all six update lists on a transition.
The output is a nonempty list of the same form, with no repeated register and no constant alternative.

In the integer model, a list denotes $\min_{(i,c)} (x_i+c)$.
Initialization and resets use $0$.
In the rational model, a list denotes $\sum_{(i,c)}2^{-c}x_i$.
Initialization and resets use $1$.
We write $C_A(w)$ and $F_A(w)$ for the costs on a finite binary word $w$, including the empty word.
Neither model reads register values when it chooses its next transition.

A property is in $\Sigma^0_2$ if it has the form $\exists a\in\N\ \forall b\in\N,\ T(z,a,b)=1$ for a computable Boolean test $T$.
It is complete if every property of this form reduces to it by a computable map on instance codes.

\begin{theorem}[Integer upper boundedness]\label{thm:int}
For the integer tables above, the property $\exists b\in\N\ \forall w,\ C_A(w)<b$ is $\Sigma^0_2$-complete under computable many-one reductions.
\end{theorem}

\begin{theorem}[Rational zero isolation]\label{thm:rat}
For the rational tables above, the property $\exists\varepsilon\in\Q_{>0}\ \forall w,\ \varepsilon\le F_A(w)$ is $\Sigma^0_2$-complete.
The same holds for numerator-one comparison, $\exists d\in\N_{>0}\ \forall w,\ 1\le dF_A(w)$.
These are equivalent forms of one property.
\end{theorem}

In both theorems, invalid codes are outside the property.
For each fixed computable Boolean matrix $T(z,a,b)$, the reduction maps $z$ computably to an admissible table.
The table has the target property exactly when $\exists a\in\N\ \forall b\in\N,\ T(z,a,b)=1$.
We do not assert a uniform transformation on indices of matrices or a lower bound on the number of registers needed.

The source automaton accepts the syntax of two-counter trials, not their legality.
Section~\ref{sec:source} gives unbounded legal drain lengths exactly when the source formula fails.
It uses the exact simulation from version 1~\cite[Section~4]{v1} to compile a bounded search into two counters.
Section~\ref{sec:trial} checks these trials with six registers and supplies the transitions used in Algorithm~\ref{alg:compile}.
Section~\ref{sec:bounds} proves that a single upper bound exists exactly when the legal drain lengths are bounded.
Section~\ref{sec:rat} counts merges on witnesses to transfer the result to rational costs.

\section{The table compiler}\label{sec:compiler}
The main construction is Algorithm~\ref{alg:compile}, which builds the six-register table.
The algorithm takes a deterministic finite automaton (DFA) $D$ on counter operations and an instance $z$.
Its output is a table of the form in Section~\ref{sec:model}.
Only $D$ and $z$ are compiler inputs. The remaining quantities in Table~\ref{tab:parameters} describe rows or witness words.

\begin{algorithm}\label{alg:compile}
\centering
\fbox{\begin{minipage}{0.91\linewidth}
\textbf{Algorithm \thealgorithm. Build the six-register binary table.}
\smallskip

\begin{tabular}{@{}r@{\quad}p{0.84\linewidth}@{}}
1. & Prepend $2^z$ increments of counter $0$ to $D$ (Section~\ref{sec:loader}). \\
2. & List parser shapes with the initial shape first (Section~\ref{sec:parser}). \\
3. & For each DFA row $q$ and shape tag $j$, create row $qW+j$ (Section~\ref{sec:parser}). \\
4. & For each bit $b$, set $u\gets 2p+1+b$ for cursor $p$ (Section~\ref{sec:parser}). \\
4a. & If $u<15$, keep the parser and registers. Set the cursor to $u$ (Section~\ref{sec:parser}). \\
4b. & Otherwise set the cursor to $0$. Decode $u-15$ and apply the parser rule (Section~\ref{sec:parser}). \\
4c. & If the code or rule is invalid, enter the sink and reset all registers (Section~\ref{sec:parser}). \\
4d. & Otherwise attach the rule's update. Resolve its DFA request as reset, keep, or step (Section~\ref{sec:parser}). \\
5. & Output $Z$ in the sink or incomplete scaling, $A_+$ before seal, and the final expression otherwise (Section~\ref{sec:parser}).
\end{tabular}
\end{minipage}}
\end{algorithm}

\begin{table}[!ht]
\centering
\caption{Compiler parameters and witness quantities.}\label{tab:parameters}
\begin{tabular}{@{}lp{0.73\linewidth}@{}}
\toprule
Symbol & Meaning and rule \\
\midrule
$D,z$ & Body DFA before loading, and instance $z\in\N$. \\
$q,j,W$ & DFA row, parser shape tag, and number of shapes. The initial shape has tag $0$. \\
$p,b,u$ & Decoder cursor, next bit, and node index $2p+1+b$. \\
$m,n$ & Drain length and number of trials in a witness. \\
$y,s$ & Nonnegative field and slack lengths in one block. Both are written in unary. \\
$\delta,\Delta$ & Sign of one move, and sum of those signs over a trial, including the drain. \\
$U,K$ & Number of final scale symbols and integer threshold. In the upper-bound argument, $K\ge0$. \\
$c,N$ & Positive margin and upper bound on the block count of a witness. \\
\bottomrule
\end{tabular}
\end{table}

\section{Legal drain lengths}\label{sec:source}
A counter operation increments or decrements one of two nonnegative counters, or tests it for zero.
A run is legal if it never decrements zero and all its zero tests succeed.
A trial starts at $(0,0)$, follows a body word accepted by a DFA, and ends with a drain.
A drain is $m$ decrements of counter $0$ followed by a zero test of counter $0$.
We call $m$ a \emph{legal drain length} if such a trial legally returns to $(0,0)$.

\begin{lemma}[Source spectrum]\label{lem:spectrum}
For each computable Boolean $T$, there is a fixed body DFA $D$ with the following property.
After prepending a loader of $2^z$ increments of counter $0$, the legal drain lengths are exactly
\[
 \{2^h : h\in\N,\ \forall a<h\ \exists b\quad T(z,a,b)=0\}.
\]
Thus the legal drain lengths are bounded exactly when $\exists a\ \forall b,\ T(z,a,b)=1$.
\end{lemma}

\begin{proof}
Call $h$ eligible when every $a<h$ has a counterexample $b$.
Fix a partial recursive code that computes $T$.
A primitive recursive evaluator takes $z$ and a guess of a pair $(h,t)$.
It returns $h$ if for each $a<h$ some $b<t$ yields a false result in the code's evaluation at bound $t$.
Otherwise it returns $0$, which is eligible.
Every eligible $h$ has finitely many required counterexamples, so one $t$ suffices for their arguments and evaluation bounds.

An increment loop guesses the pair code in virtual counter $1$. Virtual counter $0$ starts at $z$.
The compiler from version 1~\cite{v1} turns a primitive recursive function into a counter fragment.
Given its inputs and blank work counters, the fragment adds the result to a designated counter, restores the inputs, and leaves the work counters blank.
Apply \texttt{compile} in \texttt{PrimCompiler.lean} to the bounded evaluator. The declaration \texttt{SixSource.prim\_emit} supplies primitive recursiveness.
The fragment writes the result to virtual counter $2$. Clear counters $0,1$ and transfer the result to counter $0$.
The exact endpoints of this program are \texttt{SixTrialSource.virtual\_emit}.

Use the two-counter compression of version 1~\cite[Section~4]{v1}.
It encodes virtual counters $(u_i)_i$ as $(\prod_i p_i^{u_i},0)$ for distinct primes $p_i$, starting at $p_0=2$.
Use as many primes as the finite address set requires. The second counter is workspace.
For each virtual operation, \texttt{macro\_sim} in \texttt{Compression.lean} gives the packed successor if the operation is legal, and none otherwise.
For example, decrementing virtual counter $0$ divides the packed product by $2$ with remainder zero.
It takes $(2,0)$ to $(1,0)$ but has no legal run from $(1,0)$.
Substitute these fragments for operations. The theorem \texttt{substitute\_sim} in the same file preserves the relation through concatenation, choice, and iteration.
Thus the initial encoding is $(2^z,0)$, and the legal endpoints are precisely $(2^h,0)$ for eligible $h$.

The resulting operation fragment is a regular expression. Determinize its finite automaton and prepend the loader.
The resulting DFA accepts exactly the body strings in that expression after loading, regardless of legality.
The bridge from the DFA's accepted strings to legal drains is \texttt{SixSpectrum.dfa\_spectrum}.
A legal drain from $(2^h,0)$ must have length $2^h$.
If some $a$ has no counterexample, no $h>a$ is eligible. If every $a$ has a counterexample, all $h$ are eligible.
\end{proof}

\subsection{Loading prefix}\label{sec:loader}
The loader uses rows $0,\dots,2^z-1$. Each loader row advances on increment $0$ and sends every other operation to the DFA sink.
The rows of $D$ follow the loader, with the initial row of $D$ at index $2^z$.
Only accepting rows from $D$ can accept the body. The sink is last.

\section{Checking a trial with six registers}\label{sec:trial}
The registers are $X_0,X_1$ for the field values, $Z$ for scratch, $A_+,A_-$ for checks, and $B$ for the score.
At a drain entry, $X_1$ becomes the drain meter. It then stops representing counter $1$.
The parser stores two flags for whether the last field of each counter was zero.
It also stores a flag for whether $A_-$ has received its first term.

\subsection{Parser and updates}\label{sec:parser}
The macro alphabet uses the following four-bit codes, written in decimal.
The counter operation on a move or test depends on the port: body or drain.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Codes & Macro symbols in order \\
\midrule
$0,1,2,3$ & Decrement $0$, increment $0$, decrement $1$, increment $1$ \\
$4,5$ & Test $0$, test $1$ \\
$6,7,8,9$ & Field, slack first, slack second, commit \\
$10,11,12,13$ & Enter drain, close trial, seal, scale \\
$14,15$ & Unused, go to the sink \\
\bottomrule
\end{tabular}
\end{center}
Each block is one move, $y$ field symbols, $s$ pairs of slack symbols, and a commit.
Use the transition rules below. All unlisted inputs go to the sink. The sink stays in the sink.

\begin{enumerate}
\item \textbf{Ready in body.} A move or test advances the DFA. A move opens a block with a nonfresh body return port.
A test requires its counter's zero flag and leaves the body nonfresh. Enter requires DFA acceptance and changes the port to ready in drain.
Seal requires a fresh body and enters scaling.
\item \textbf{Ready in drain.} A decrement of counter $0$ opens a block with a drain return port. A test of counter $0$ requires its zero flag and enters close-only.
\item \textbf{Block.} At entry set the stage to fields and clear the field-seen flag. In the fields stage, field sets the flag and keeps the stage.
From fields or between-pairs, slack first enters half-pair. From half-pair, slack second enters between-pairs. Neither changes the flag.
From fields or between-pairs, commit returns to the block's ready port. Set that counter's zero flag exactly when the field-seen flag is false. Activate minus on a minus commit.
\item \textbf{Close-only.} Close returns to fresh body at DFA row $0$ and sets both zero flags. Keep the minus-active flag.
\item \textbf{Scaling.} Scale keeps the parser state. It changes only the register values listed below.
\end{enumerate}
The flags start at true for both zeros and false for minus. Tests read flags, not register values.

Here are the integer updates. An assignment not listed keeps its register. All assignments on a symbol use old values.
\begin{center}
\begin{tabular}{@{}lp{0.69\linewidth}@{}}
\toprule
Symbol or case & Update \\
\midrule
Open body block & $B\gets B-\delta$, with move sign $\delta\in\{-1,1\}$. \\
Open drain block & $B\gets B+1$, $X_1\gets X_1+1$. Drain uses only decrement $0$. \\
Field for counter $i$ & $X_i\gets X_i-1$, $Z\gets Z+1$. \\
First slack symbol & $X_i\gets X_i+1$. Subtract $1$ from each active check register. \\
Second slack symbol & Subtract $1$ from each active check register. \\
Commit of sign $\delta$ & Merge old $X_i$ into $A_\delta$ by a minimum. On the first minus commit, replace $A_-$ instead. Set $X_i\gets Z$ and reset $Z$. \\
Enter drain & Reset $X_1$. \\
Close trial & $B\gets\min(B+1,X_1)$. Reset $X_0,X_1,Z$. \\
Scale & $A_+\gets A_++1$. If minus is active, $A_-\gets A_--1$. \\
Sink & Reset every register. \\
\bottomrule
\end{tabular}
\end{center}
The plus check is always active. Minus becomes active at its first commit and remains active across trials.
Each commit uses old $X_i$ once in the check update and old $Z$ once in the field update.
The close uses old $X_1$ once in the score update. The other updates use only disjoint self terms or resets.

The binary decoder reads each code most significant bit first and acts on the fourth bit.
Its cursor is a node of the depth-four decoding tree, numbered from root $0$.
On bit $b$ from node $p$, the next node is $2p+1+b$. Nodes below $15$ perform no action.
A node at least $15$ delivers the code given by its index minus $15$ and returns the cursor to $0$.

To enumerate shapes, replace the body DFA row by a placeholder.
Start with the initial shape. Then enumerate each phase with both zero flags, the minus flag, and each of the $15$ cursor values.
The phases are close-only, scaling, sink, ready at each port, and blocks at each port.
The ports are fresh body, nonfresh body, and drain.
A block shape records its change (one of four body moves or a drain move), its phase within the block, and its field-seen flag.
Use the first occurrence when two shape entries agree. A body move or test requests a DFA step.
Close and sink request row $0$. Steps that leave the body row unchanged keep it. For phases without a body row, use row $0$.

Before seal the output is $A_+$. In the sink or at an incomplete code after seal, the output is $Z$.
In the complete scaling phase, the output is the minimum of $B$ and the active check registers.
The rational table uses the same expressions with the interpretation in Section~\ref{sec:model}.

\subsection{The check extracted from each block}\label{sec:check}
Suppose a block changes the field for counter $i$ from $x$ to $y$ and uses slack $s$.
The check term inserted at commit is $x-y+s$.
Every later block subtracts twice its slack from this term through the group update.
After $U$ scale symbols, its final contribution to the check of sign $\delta$ is
\[
 x-y+s-2S_{\rm later}+\delta U,
\]
where $S_{\rm later}$ sums the slack after this block across all trials.
The initial plus term has final contribution $U-2S$, where $S$ is the total slack.
There is no initial minus term because the first minus commit replaces it.

If the final cost exceeds $K\ge0$, every such term exceeds $K$.
Consequently $K+2S<U$, and each change satisfies the weaker inequality
\begin{equation}\label{eq:weak}
 y\le x+\delta U+s.
\end{equation}
Zero tests enforce a zero field. The scratch register starts each block at zero, so the new physical field is exactly $y$.
During the drain only $X_0$ changes as a field. We retain the last logical field for counter $1$ in the proof, not in a register.

\subsection{Why net imbalance detects spurious trials}\label{sec:sound}
\begin{lemma}[Trial soundness]\label{lem:sound}
Suppose the fields start at zero, satisfy \eqref{eq:weak}, and are zero at their tests.
If the trial's total slack is less than $U$, its net imbalance $\Delta$ is nonnegative.
If $\Delta=0$, the trial is a legal run from $(0,0)$ to $(0,0)$.
Here $\Delta$ counts increments minus decrements across both counters, including the drain.
\end{lemma}

\begin{proof}
Let $v_i$ count the signed changes of counter $i$ at a position, and let $f_i$ be its current logical field.
Define the excess $E_i=f_i-Uv_i$. On a change with slack $s$, inequality~\eqref{eq:weak} gives $E_i'\le E_i+s$.
Thus the excess can increase on any interval by at most that interval's slack.
At the start $E_i=0$. At every position, $E_i<U$ by the prefix slack bound.
If $v_i$ were negative, the nonnegative field would give $E_i\ge U$. Thus neither formal counter ever goes negative.
In particular, $\Delta$ is the sum of two nonnegative terminal counters.

If $\Delta=0$, both terminal counters are zero, so their terminal excesses are nonnegative.
At a zero test of a positive formal counter, the zero field gives $E_i\le -U$.
The suffix slack bound then makes the terminal excess strictly negative, a contradiction.
Thus every zero test is legal. The prefix bound already excludes an illegal decrement.
\end{proof}

\paragraph{Small trial.}
Take a body consisting of one increment of counter $0$ and a drain of length $1$.
Use $U=9$. The body block has field $9$ and slack $3$. The drain block has field $0$ and slack $1$.
After the body block, $X_0=9$, $A_+=-6$, and $B=-1$.
The drain sets the meter to $1$ and inserts $10$ into $A_-$. It leaves $A_+=-8$.
Close sets $B=1$. After seal and nine scale symbols, both check registers are $1$, so the cost is $1$.

\section{Bounds and amplification}\label{sec:bounds}
For any completed trial of drain length $m$, the score update over the full trial is
\begin{equation}\label{eq:score}
 B' = \min(B+1-\Delta,m).
\end{equation}
The move symbols subtract the signed changes from $B$, and the drain meter counts the drain blocks.
Close merges that meter into the score and resets the fields and scratch for the next trial.

Suppose every legal drain length is at most $K\ge0$.
Before seal, $A_+\le0$ because it starts at zero and only decreases under slack and minima.
The sink and incomplete scale codes give cost zero. In the latter case, scratch remains zero from the last trial close or initialization.
Every other word with cost above $K$ parses as completed trials followed by seal and $U$ scale symbols.
Section~\ref{sec:check} gives the inequalities of Lemma~\ref{lem:sound} for each trial.
If $\Delta>0$, equation~\eqref{eq:score} cannot increase the score. If $\Delta=0$, the legal drain gives $B'\le m\le K$.
Induction from $B=0$ rules out cost above $K$ in either case.

Conversely, suppose there is a legal trial of drain length $m>K$.
Repeat it $n=K+1$ times and take each field to be $U$ times the actual counter after its move.
Use a positive integer margin $c=K+1$.
If the body word has length $\ell$, set $N=n(m+\ell)$, an upper bound on the number of change blocks.
Set $P_0=0$ and $P_{j+1}=3P_j+c$.
For a block with $j$ remaining operation positions after it, use slack $s=c+2P_j$.
Count tests in the body positions but give them no slack. Count only decrements as drain positions.
Backward induction gives $S_{\rm later}\le P_j$ and $S\le P_N$.
Set $U=c+2P_N$. Although fields depend on $U$, the slack lengths do not.

With exact fields, $x-y+\delta U=0$ at each move. Each final check term is therefore at least $c$.
The initial plus term is also at least $c$. Every test is accepted because its legal field is zero.
Each trial has $\Delta=0$, so $n$ repeats give $B=\min(n,m)>K$.
This produces a binary word of cost above $K$.
The finite row enumeration in Algorithm~\ref{alg:compile} is computable, including the variable-length loader.
Lemma~\ref{lem:spectrum} now gives hardness for Theorem~\ref{thm:int}.
For membership, decode the universally quantified word and evaluate the finite table with exact integer comparison.
The matrix includes the decidable admissibility check and places no constraint on an invalid word code.

\section{Rational transfer and exact comparison}\label{sec:rat}
Write $\rho(x)=2^{-x}$ for the weight of an integer value $x$.
Each integer shift adds an offset $u$, and its rational counterpart multiplies by $\rho(u)$.
An integer minimum corresponds to a maximum of weights, whereas the rational expression adds those weights.
Induction on the updates and output therefore gives $\rho(C_A(w))\le F_A(w)$ for the shared table.
An integer bound $b$ gives the positive rational lower bound $2^{-b}$ for every word.

The other direction uses the particular witnesses in Section~\ref{sec:bounds}, not arbitrary words.
In these witnesses, the fields, drain meter, and scratch hold one term each, of weight $\rho(x)$ for their integer value $x$.
Assign a multiplicity bound to each group and to the score.
A shift does not change this bound. A merge of an accumulator with a one-term register adds at most one to its bound.
This follows from $M\rho(x)+\rho(y)\le (M+1)\rho(\min(x,y))$.
The first minus commit uses only one term. There are at most $N$ commits and exactly $n$ closes.
The check registers thus have multiplicity at most $N+1$ each, and the score has multiplicity at most $n+1$.

Use a legal drain of length $m\ge n$, and choose $c=N+n$ in the witness.
Both active integer checks are at least $c$, and the integer score is $n$.
The rational output is at most
\[
 2(N+1)2^{-(N+n)}+(n+1)2^{-n}\le(n+3)2^{-n},
\]
since $N+1\le2^N$. For any $r\in\N$, take $n=2r+4$. Then $(n+3)2^{-n}<2^{-r}$.
Unbounded legal drain lengths provide a witness for every $r$. Thus the costs approach zero in the nonbounded case of the reduction.
This proves hardness of rational zero isolation. The two rational predicates are equivalent because a positive lower bound $\varepsilon$ admits an integer $d\ge1/\varepsilon$.

For membership, maintain a common positive denominator, initially $1$, and double it on each bit.
A reset uses the new denominator as its numerator. A factor $2,1,1/2$ contributes the old numerator multiplied by $4,2,1$, respectively.
Double the denominator once more for the final output list and sum its scaled numerators. All calculations use natural numbers.
If $p/q$ is the resulting cost, compare $dp$ with $q$ exactly.
The admissibility check, positive $d$, and decoded-word comparison form the computable matrix for the rational properties.

\section{Scope and related work}
Almagor et al.~\cite[Section~7(1)]{acmp} asked the integer upper-boundedness question.
Draghici et al.~\cite{dpr} proved decidability for up to two registers in the integer min-plus setting with resets.
They conjectured decidability for arbitrary register counts. Version 1~\cite{v1} refuted that conjecture with Lean-verified undecidability at $12$ registers.
Its paper proof gave $\Sigma^0_2$-completeness at $13$ registers.
Its Corollary~5 also gave a paper proof of $\Sigma^0_2$-completeness for rational zero isolation and numerator-one comparison at $13$ registers.
He~\cite{he-int} reported $\Sigma^0_2$-completeness at $12$ registers in independent concurrent work.
Theorem~\ref{thm:int} lowers the register count to six without increasing the alphabet or shift set.

Czerwi\'nski et al.~\cite{clmpw} studied zero isolation of weighted automata over nonnegative rationals.
Their results include undecidability for nonlinear copyless CRAs, with the linear copyless case left open.
He~\cite{he-wa} independently reported $\Sigma^0_2$-completeness for numerator-one comparison and zero isolation with a linearly ambiguous weighted-automaton denominator.
That result uses a different model and does not give a six-register CRA bound.
We do not claim a new weighted-automata theorem, an exact rational infimum formula, or priority over concurrent work.

\section{Lean verification and replay}\label{sec:verify}
The table lists the exact Lean declarations that verify the main statements and selected proof steps.
\texttt{SixChallenge.lean} fixes the statements and imports no solution.
The integer evaluator uses $\Z\cup\{+\infty\}$ for codes that can be invalid. Admissibility and finite initial values ensure finite costs.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration \\
\midrule
Integer theorem & \texttt{SixInteger.answer} \\
Rational theorem & \texttt{SixRatUpper.answer} \\
Source spectrum & \texttt{SixSpectrum.dfa\_spectrum} \\
Trial soundness & \texttt{SixTrialSound.trial\_sound} \\
Score recurrence & \texttt{SixTrials.score\_trial} \\
All binary inputs & \texttt{SixParse.bit\_bound} \\
Raw row compiler & \texttt{SixCompile.compile\_eq} \\
Integer witnesses & \texttt{SixAmplify.above} \\
Rational witnesses & \texttt{SixRatWitness.below} \\
Exact dyadic evaluation & \texttt{SixDyadic.cost\_sound} \\
\bottomrule
\end{tabular}
\end{center}
The code location is \url{\codeurl}. In the Lean project directory, run:
\begin{verbatim}
lake build SixChallenge
lake build SixVerify
\end{verbatim}
The project pins Lean and Mathlib. The first command builds the frozen specification separately.
The second checks both original propositions with the answer declarations and reports their transitive axioms.
The only axioms are \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\subsection*{Research-system disclosure}
This work received material assistance from Beyond, a research system operated by Nth Research Collective.
The author accepts responsibility for the claims, proofs, and verification artifacts.

\end{document}